\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathcal D}
\newcommand{\J}{\mathcal J}
\newcommand{\G}{\mathcal G}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\diff}{\mathbin{\triangle}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\title{The sharp asymptotic constant in the\\ planar Saint-Venant inequality}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the optimal quadratic coefficient in the planar Saint-Venant
inequality as the Fraenkel asymmetry tends to zero. For bounded open sets
of area $\pi$, the limiting infimum of the relative torsion deficit divided
by the squared asymmetry is $\pi^2/(4\pi+8\log 2-\pi^2)$. Smooth strictly
convex domains attain the same limit, which is strictly smaller than the
value $\pi^2/8$ for ellipses. We identify the first-order profile in measure
of every asymptotically minimizing sequence, up to translations and rotations.
The proof extracts a boundary displacement from the torsion functions
by estimating the lengths of intervals of positivity on radial lines.
The resulting sharp trace inequality involves the $L^1$ distance to the
first harmonics. We solve its dual problem by holomorphic subordination.
\end{abstract}

\section{Introduction}

Let $B$ be the open unit disk in $\R^2$. For a bounded open set
$\Omega\subset\R^2$ of area $\pi$, let $u_\Omega\in H^1_0(\Omega)$ solve
\[
 \int_\Omega \nabla u_\Omega\cdot\nabla\psi\dd x
   =\int_\Omega\psi\dd x
 \qquad\text{for all }\psi\in H^1_0(\Omega).
\]
Here $H^1_0(\Omega)$ is the closure of $C^\infty_c(\Omega)$ in $H^1(\Omega)$.
We write
\[
 T(\Omega)=\int_\Omega u_\Omega\dd x,\qquad
 A(\Omega)=\frac{1}{\pi}\inf_{z\in\R^2}|\Omega\diff(z+B)|
\]
for the torsional rigidity and the Fraenkel asymmetry. A translate attaining
the infimum is called a best disk. Such a disk exists since the overlap is
continuous in $z$, has positive integral over the centers, and vanishes
for $|z|$ large.

The Saint-Venant inequality gives $T(\Omega)\le T(B)=\pi/8$.
The quadratic stability inequality bounds the relative deficit from below
by a positive multiple of $A(\Omega)^2$. We study the best such multiple
in a shrinking neighborhood of the family of disks. For $A(\Omega)>0$ set
\[
 \J(\Omega)=\frac{1-8T(\Omega)/\pi}{A(\Omega)^2}.
\]
Area-preserving linear deformations of the disk give the upper bound
$\pi^2/8$ for the asymptotic infimum. The precise value requires an
infinite family of Fourier modes.

\begin{theorem}\label{thm:constant}
Let $\mathcal U$ denote the bounded open subsets of $\R^2$ of area $\pi$,
and let $\mathcal C\subset\mathcal U$ consist of the smooth strictly
convex domains. For either $\mathcal X=\mathcal U$ or $\mathcal X=\mathcal C$,
\begin{equation}\label{eq:main}
 \lim_{\eps\downarrow0}
 \inf_{\substack{\Omega\in\mathcal X\\0<A(\Omega)\le\eps}}\J(\Omega)
 = C_* := \frac{\pi^2}{4\pi+8\log 2-\pi^2}
 < \frac{\pi^2}{8}.
\end{equation}
In particular, $C_*\simeq 1.197485060676$.
\end{theorem}

We describe the limiting shape using the area coordinate
\[
 e_\theta=(\cos\theta,\sin\theta),\qquad
 x=r e_\theta,\qquad s=\frac{r^2-1}{2},\qquad dx=ds\dd\theta .
\]
On $\T=\R/(2\pi\mathbb Z)$ we use Lebesgue measure $d\theta$ of total
mass $2\pi$. For a measurable function $b$ on $\T$ let
\[
 G(b)=\{r e_\theta:r>0,\ (r^2-1)/2<b(\theta)\}.
\]
The possible omission of the origin is immaterial for comparisons in
measure. Define the continuous, $\pi$-periodic function
\begin{equation}\label{eq:profile}
 p_*(\theta)=\frac{4}{\pi}\sum_{j=1}^\infty
 \frac{\sin(j\pi/2)}{j(2j-1)}\cos(2j\theta).
\end{equation}

\begin{theorem}\label{thm:profile}
Suppose $\Omega_k\in\mathcal U$, $0<A(\Omega_k)\to0$, and
$\J(\Omega_k)\to C_*$. Translate each $\Omega_k$ so that $B$ is a best
disk, and put $a_k=|\Omega_k\diff B|$. Then
\begin{equation}\label{eq:rigidity}
 \inf_{\beta\in\R}
 \left|\Omega_k\diff G\left(
     \frac{a_k}{\|p_*\|_1}p_*(\,\cdot-\beta)\right)\right|=o(a_k).
\end{equation}
\end{theorem}

The conclusion holds for every choice of best disks. It concerns the
sets in measure and allows holes, disconnected components, and sequences
of unbounded diameter.

\subsection{Relation to previous work}

Brasco, De Philippis and Velichkov \cite{BDPV} established the sharp
quadratic order of stability in Fraenkel asymmetry. For nearly spherical
sets their second variation of the torsion energy involves the Dirichlet
energy of the harmonic extension of the boundary displacement and a
boundary $L^2$ term \cite[Theorem~3.3 and Lemma~3.4]{BDPV}.
Barbato and Salerno \cite[Theorem~1.2]{BS} proved local $H^{1/2}$
stability for a broader class of functionals of the torsion function
on nearly spherical sets. For general open sets, Guerra, Machado and
Ramos \cite[Theorem~1.2]{GMR} obtained a computable dimensional constant
in the global quadratic Saint-Venant inequality by studying the level
sets of the torsion function. They left numerical optimization of the
constant aside.

The distinction between the global stability constant and the limiting
quotient near a disk also arises for the planar isoperimetric inequality.
Bianchini, Croce and Henrot \cite[Theorem~2.13]{BCH} determined the
asymptotic infimum for the perimeter deficit and squared Fraenkel
asymmetry along regular sets approaching a disk. Here we compute the
corresponding asymptotic infimum for torsion over all of $\mathcal U$.
The theorem and lemma numbers cited above refer to the arXiv versions.

\subsection{The limiting variational problem}

Write $h_n=(2\pi)^{-1}\int_\T h(\theta)e^{-in\theta}\dd\theta$.
For real $h\in H^{1/2}(\T)$ of mean zero define
\begin{equation}\label{eq:forms}
 Q(h)=2\pi\sum_{|n|\ge2}(|n|-1)|h_n|^2,\qquad
 \D(h)=\inf_{y\in\R^2}\int_\T |h(\theta)-y\cdot e_\theta|\dd\theta .
\end{equation}
We use the Fourier characterization $\sum_n(1+|n|)|h_n|^2<\infty$
of $H^{1/2}(\T)$. The form $Q$ is the Dirichlet energy of the harmonic
extension minus $\|h\|_2^2$. Its kernel on mean-zero data consists of
the first harmonics. These are precisely the infinitesimal translations
of the disk, so minimizing over centers leads to the distance $\D$.
The limiting quotient is
\begin{equation}\label{eq:model}
 \frac{2\pi Q(h)}{\D(h)^2},\qquad \D(h)>0.
\end{equation}

Two issues enter the proof. First, convergence to a disk in measure
gives no boundary parametrization on which to evaluate $Q$.
In Section~\ref{sec:compact} we obtain $h$ as the trace of a rescaled
difference of torsion functions inside $B$. The identity
$2u_B=-s$ in $B$ makes the radial derivative in the $s$ coordinate
particularly useful. Along a ray, every interval of positivity that
starts at a zero of $2u_\Omega$ must depart from slope $-1$ by an
amount that controls the length of the interval. This estimate yields
both a first-order description of the set and a second-order bound
for its torsion deficit.

Second, optimizing \eqref{eq:model} requires the exact $L^1$ distance
in \eqref{eq:forms}. Section~\ref{sec:circle} passes to bounded dual
functions with vanishing first harmonics. A holomorphic map into a
strip then factors through a disk map vanishing to order at least two
at the origin. Comparison
of integral means determines all the maximizing dual functions, including
their mean. In Section~\ref{sec:recovery} we realize \eqref{eq:model}
for trigonometric polynomials by smooth strictly convex perturbations
and complete the proofs of both theorems.

\section{Compactness at quadratic order}\label{sec:compact}

The following proposition gives the lower bound by the limiting
variational problem and records the centering condition on the trace.

\begin{proposition}\label{prop:compact}
Let $\Omega_k\in\mathcal U$ have $B$ as a best disk, and suppose
$0<a_k=|\Omega_k\diff B|\to0$ and $\sup_k\J(\Omega_k)<\infty$.
Along a subsequence there is a real $h\in H^{1/2}(\T)$ such that
\begin{gather}
 \int_\T h\dd\theta=0,\qquad \D(h)=\|h\|_1=1,\qquad
 |\Omega_k\diff G(a_k h)|=o(a_k), \label{eq:compact}\\
 \liminf_{k\to\infty}\J(\Omega_k)\ge 2\pi Q(h).
 \label{eq:compact-lower}
\end{gather}
\end{proposition}

We suppress the index $k$ throughout the proof. Integrals without a
specified region in the plane are over $\R^2$, and functions in
$H^1_0(\Omega)$ are extended by zero. We use $C$ for constants uniform
along the sequence, allowing dependence on an upper bound for $\J$.
A subscript indicates additional dependence. Thus $o_d(t^2)/t^2\to0$
for each fixed $d$.

\subsection{Localization of the energy}

Set
\[
 v=2u_\Omega,\qquad v_0=(-s)_+,\qquad
 \chi=\ind_\Omega,\qquad \chi_0=\ind_B,\qquad
 D=\frac{\pi}{2}-4T(\Omega).
\]
Testing the equation with $v$ gives
\begin{equation}\label{eq:weak}
 \int|\nabla v|^2=2\int v=4T(\Omega),\qquad
 \|\nabla v\|_2+\|v\|_2\le C .
\end{equation}
For the uniform bound we use the elementary planar estimate
\begin{equation}\label{eq:sob}
 \|z\|_{L^2(\R^2)}\le \|\nabla z\|_{L^1(\R^2)}
\end{equation}
for compactly supported $H^1$ functions. For smooth $z$ bound $|z|$
by the integral of $|\partial_1 z|$ on the horizontal line and also
by the integral of $|\partial_2 z|$ on the vertical line. Multiplication
and integration give \eqref{eq:sob}, which extends by mollification.
The gradient of the zero extension vanishes almost everywhere off
$\Omega$ by approximation. Thus $\|v\|_2\le\sqrt{\pi}\|\nabla v\|_2$,
which yields \eqref{eq:weak} and also gives coercivity for the weak
Dirichlet problem.

We will use $\ind_{\{v>0\}}=\chi$ almost everywhere. Testing with the
negative part gives $v\ge0$. If $b\ge0$ is smooth with compact support
in $\Omega$ and $-\Delta b\le2$, comparison with test function
$(b-v)_+\in H^1_0(\Omega)$ yields $b\le v$ almost everywhere.
A countable family of scaled bumps has positivity sets covering $\Omega$.
These truncation tests follow from the Sobolev chain rule and approximation
in $H^1_0(\Omega)$.

The normalization $a=\pi A(\Omega)$ gives $\J(\Omega)=2\pi D/a^2$.
In particular $D\le K a^2$ for some fixed $K>0$. We first work at a
scale that also measures the distance of the displaced area from the
unit circle. Define
\begin{equation}\label{eq:scale}
 q=\min\{2|s|,1\},\qquad t^2=\int q|\chi-\chi_0|,\qquad
 \frac{a^2}{8\pi}\le t^2\le a .
\end{equation}
Indeed, for $0<\rho<1$ the band $\{q<\rho\}$ has area $2\pi\rho$.
Taking $\rho=a/(4\pi)$ leaves at least $a/2$ of the symmetric difference
outside this band. We shall prove that $a/t$ stays away from zero
along the extracted subsequence.

Fix $d_0=1/8$. For $0<d\le d_0$, take a smooth cutoff
$\eta=\eta_d(s)$ with values in $[0,1]$, equal to one on $s\le d$
and zero on $s\ge2d$. Put
\[
 E_d=\int\eta|\nabla v+x\chi|^2+\int(1-\eta)|\nabla v|^2 .
\]
An exact identity is
\begin{equation}\label{eq:identity}
 D=E_d-\int(\eta |x|^2-1)(\chi-\chi_0)
       +2\int\big(\diver(\eta x)-2\big)v .
\end{equation}
In fact, $\chi\nabla v=\nabla v$ almost everywhere, so integration by
parts turns the cross term in $E_d$ into $-2\int\diver(\eta x)v$.
Now use \eqref{eq:weak}, $\int\eta |x|^2\chi_0=\pi/2$, and
$\int(\chi-\chi_0)=0$. This computation holds for every choice of
the center of the reference disk, in coordinates about that center.

\begin{lemma}\label{lem:tail}
We have $E_{d_0}+|D|\le Ct^2$. For every fixed $c>0$,
\begin{equation}\label{eq:tail}
 \|\nabla v\|_{L^2(s>c)}=O_c(t),\qquad
 \|v\|_{L^2(s>c)}=O_c(t^2),\qquad
 \int_{s>c}v=O_c(t^3).
\end{equation}
In particular the last term of \eqref{eq:identity} is $o_d(t^2)$.
\end{lemma}

\begin{proof}
By \eqref{eq:scale}, $|\Omega\cap\{s>c\}|=O_c(t^2)$. Let $\zeta$
vanish on $s\le c/2$ and equal one on $s\ge c$, with a smooth transition
and bounded gradient. Both $\zeta v$ and its gradient vanish almost
everywhere outside $\Omega\cap\{s>c/2\}$. By \eqref{eq:sob},
\begin{equation}\label{eq:iterate}
 \|\zeta v\|_2\le C_c t\big(
 \|\nabla v\|_{L^2(s>c/2)}+\|v\|_{L^2(s>c/2)}\big).
\end{equation}
Using \eqref{eq:weak} first gives $\|v\|_{L^2(s>c)}=O_c(t)$ and hence
$\int_{s>c}v=O_c(t^2)$. Since $|\eta |x|^2-1|\le C_d q$ and
$\diver(\eta x)-2$ is bounded and vanishes on $s\le d$,
\eqref{eq:identity} gives $|D-E_d|\le C_d t^2$. Apply this with $d=d_0$,
using $E_{d_0}\ge0$ and $D\le K a^2\le 8\pi K t^2$.

Pointwise, $|\nabla v|^2$ is bounded by twice the energy density of
$E_{d_0}$ plus $2\eta_{d_0}|x|^2\chi$. On $s>c$ the integral of the
latter term is $O_c(t^2)$ since the cutoff has bounded support. This
proves the gradient estimate in \eqref{eq:tail}. Applying
\eqref{eq:iterate} again gives the improved $L^2$ bound, and
Cauchy--Schwarz on $\Omega\cap\{s>c\}$ gives the last bound.
\end{proof}

\subsection{The interior limit}

Write $w=v-v_0$. On $s\le d_0$ the decomposition
\begin{equation}\label{eq:gradw}
 \nabla w=(\nabla v+x\chi)-x(\chi-\chi_0)
\end{equation}
gives an $L^1$ bound $Ct+Ca$ by Lemma~\ref{lem:tail}. On $s>d_0$
we use the gradient bound there and the area estimate of the lemma.
Consequently \eqref{eq:sob} and \eqref{eq:gradw} give
\begin{equation}\label{eq:interior}
 \|w\|_2\le Ct,\qquad
 \int_{s<-c}|\nabla w|^2\le C_c t^2\qquad(0<c<1/2),
\end{equation}
where the second estimate uses $|\{s<-c\}\setminus\Omega|\le t^2/(2c)$.
By local Rellich compactness and diagonal extraction we can assume
\begin{equation}\label{eq:weak-limit}
 \frac{a}{t}\to\lambda,\qquad
 \frac wt\to W\ \text{strongly in }L^2_{\rm loc}(B)
 \ \text{and weakly in }H^1_{\rm loc}(B).
\end{equation}
Here $0\le\lambda\le\sqrt{8\pi}$.

On $U_c=\{s\le-c\}\setminus\Omega$ one has $|w|\ge c$ almost everywhere.
Since $|U_c|\to0$, strong local convergence implies
\[
 \frac{c^2}{t^2}|U_c|\le\int_{U_c}|w/t|^2=o_c(1).
\]
Thus
\begin{equation}\label{eq:missing}
 |\{s\le-c\}\setminus\Omega|=o_c(t^2).
\end{equation}
By \eqref{eq:gradw} the fields $(\nabla v+x\chi)/t$ and $\nabla w/t$
differ by $o_c(1)$ in $L^2(s<-c)$. Weak lower semicontinuity on these
interior disks and exhaustion of $B$ now give
\begin{equation}\label{eq:lsc}
 W\in H^1(B),\qquad
 \liminf\frac{E_d}{t^2}\ge\int_B|\nabla W|^2\dd x
 \qquad(0<d\le d_0).
\end{equation}
Finiteness follows from Lemma~\ref{lem:tail} with $d=d_0$ and the
global $L^2$ bound in \eqref{eq:interior}.

On annuli away from the origin we use the absolutely continuous
representatives on almost every ray, given by Sobolev slicing in
$(s,\theta)$. The energy density of a function $Z$ is
\[
 |\nabla Z|^2=(1+2s)|\partial_s Z|^2+
                   (1+2s)^{-1}|\partial_\theta Z|^2.
\]
On $-1/4<s<0$ the slices of $W$ are continuous in $L^2(\T)$ up to $s=0$.
In fact, integrating the radial derivative between two slices and using
Cauchy--Schwarz bounds their $L^2$ distance by
$\sqrt{2|s_1-s_2|}\,\|\nabla W\|_{L^2(B)}$. Write $f=W(0,\cdot)$
for the resulting trace. For each fixed $0<2d<d_0$ we have
\begin{equation}\label{eq:slices}
 \|W(-d,\cdot)-f\|_2\le C\sqrt d,\qquad
 w(-d,\cdot)/t\longrightarrow W(-d,\cdot)\quad\text{in }L^2(\T).
\end{equation}
For the second assertion, put $Z=w/t-W$ on the cylinder
$J\times\T$ with $J=(-3d/2,-d/2)$. Averaging the fundamental theorem
of calculus for $|Z|^2$ over initial levels in $J$ gives
\[
 \|Z(-d,\cdot)\|_2^2
 \le d^{-1}\|Z\|_{L^2(J\times\T)}^2+
    2\|Z\|_{L^2(J\times\T)}\|\partial_s Z\|_{L^2(J\times\T)} .
\]
The right hand side tends to zero by \eqref{eq:weak-limit}.
In what follows we first pass to the limit along the sequence at fixed
$d$, then send $d$ to zero.

\subsection{Intervals of positivity on a ray}

Fix $0<2d<d_0$ and let $I=[-d,2d]$. The radial part of $E_{d_0}$
controls the error in the slope of $v$ on its positivity set. More
precisely, put
\[
 e=\partial_s v+\chi,\qquad
 L(\theta)=\int_I |e(s,\theta)|^2\dd s .
\]
Since $\partial_r v+r\chi=r e$ and $r^2\ge 1-2d$ on $I$,
\begin{equation}\label{eq:slope}
 \int_\T L(\theta)\dd\theta\le Ct^2
\end{equation}
with $C$ independent of $d$.

\begin{lemma}\label{lem:intervals}
There is a measurable $b=b_{k,d}:\T\to I$ such that
\begin{align}
 \int_{\{s\in I\}}\big|\chi-\ind_{\{s<b(\theta)\}}\big|\dd x
       &\le Ct^2+o_d(t^2), \label{eq:extra}\\
 \limsup\|b/t-f\|_2 &\le C\sqrt d . \label{eq:height}
\end{align}
The constants are independent of $d$.
\end{lemma}

\begin{proof}
On almost every ray the representative of $v$ is nonnegative and
absolutely continuous on $I$, and its positivity indicator agrees
almost everywhere with $\chi$. Let $N$ be the set of angles for which
$v(-d,\theta)=0$. There $w(-d,\theta)=-d$. By \eqref{eq:slices},
$|N|=O_d(t^2)$, and strong convergence on the slice then gives
\[
 \frac{d^2}{t^2}|N|=\int_N |w(-d,\theta)/t|^2\dd\theta=o_d(1).
\]
Set $b=0$ on $N$. Elsewhere let $b$ be the first zero of $v$ in $I$,
with $b=2d$ if there is no zero. These choices are measurable, since
the representatives are obtained by integrating the measurable radial
derivative from the initial slice, and a minimum on a fixed closed
interval can be tested on a countable dense subset.

For $\theta\notin N$, $v$ is positive from $-d$ up to $b$. Integration
yields
\[
 v(b,\theta)=w(-d,\theta)-b+\int_{-d}^{b}e(s,\theta)\dd s .
\]
The left hand side can be positive only when $b=2d$. If $P_I$ denotes
metric projection onto $I$, we obtain
\begin{equation}\label{eq:clip}
 b=P_I\left(w(-d,\theta)+\int_{-d}^{b}e(s,\theta)\dd s\right).
\end{equation}
Every further interval $(l,h)$ of positivity starts at a zero and
ends with a nonnegative value, including when $h=2d$. Hence
\[
 h-l\le v(h,\theta)-v(l,\theta)+h-l
      =\int_l^h e\dd s
      \le (h-l)^{1/2}\left(\int_l^h e^2\dd s\right)^{1/2}.
\]
It follows that the sum of the lengths of all these disjoint intervals
is at most $L(\theta)$. Integration using \eqref{eq:slope}, with the
error $3d|N|$ on the exceptional rays, proves \eqref{eq:extra}.

By contraction of $P_I$ in \eqref{eq:clip},
\[
 \left\|\frac bt-P_{I/t}\left(\frac{w(-d,\cdot)}t\right)\right\|_2
 \le \frac{(3d\int_\T L\dd\theta)^{1/2}}{t}
      +\frac{d|N|^{1/2}}{t}
 \le C\sqrt d+o_d(1).
\]
The projected functions converge in $L^2$ to $W(-d,\cdot)$ by
\eqref{eq:slices}, contraction, and dominated convergence applied to
$P_{I/t}(W(-d,\cdot))$. The first estimate in \eqref{eq:slices} now
gives \eqref{eq:height}.
\end{proof}

\subsection{The symmetric difference and the choice of center}

For any two heights $b_1,b_2$ let $\widehat b_i=\max\{b_i,-1/2\}$.
The area coordinate gives
\begin{equation}\label{eq:graph}
 |G(b_1)\diff G(b_2)|=\|\widehat b_1-\widehat b_2\|_1
 \le\|b_1-b_2\|_1.
\end{equation}
Outside $I$, $G(b)$ from Lemma~\ref{lem:intervals} agrees in measure
with $B$, and \eqref{eq:scale} bounds the discrepancy of $\Omega$ from
$B$ there by $O_d(t^2)$. Thus
\[
 \frac{|\Omega\diff G(tf)|}{t}
 \le O_d(t)+\sqrt{2\pi}\,\|b/t-f\|_2.
\]
By \eqref{eq:height} the limsup is at most $C\sqrt d$. The left hand
side is independent of $d$, so
\begin{equation}\label{eq:first}
 |\Omega\diff G(tf)|=o(t).
\end{equation}
Since $\widehat{tf}/t\to f$ in $L^1$, comparison of areas and
symmetric differences with $B$ gives $\int_\T f\dd\theta=0$ and
$\lambda=\|f\|_1$.

For $y$ in a fixed bounded subset of $\R^2$ and $t$ small, the disk
$ty+B$ contains the origin. Its radial endpoint is
\[
 t y\cdot e_\theta+\sqrt{1-t^2|y|^2+t^2(y\cdot e_\theta)^2}.
\]
Consequently its height in the $s$ coordinate satisfies
\begin{equation}\label{eq:translate}
 b_{t,y}(\theta)=t y\cdot e_\theta+O(t^2)
\end{equation}
uniformly in $\theta$ and in such $y$. By \eqref{eq:graph} and
\eqref{eq:first}, for each $y$ we have
\[
 \frac{|\Omega\diff(ty+B)|}{t}
 \longrightarrow\int_\T|f-y\cdot e_\theta|\dd\theta .
\]
Minimality of the center zero proves
\begin{equation}\label{eq:center}
 \lambda=\|f\|_1=\D(f).
\end{equation}

\subsection{The second-order bound and the scale of the trace}

The area error $O(t^2)$ in \eqref{eq:extra} is of the same order as
the deficit. In the moment term of \eqref{eq:identity} it is multiplied
by a factor of order $d$. To use this fact while keeping track of
mass farther from the circle, put
\[
 M_d=\int_{s\le2d}2|s||\chi-\chi_0|\dd x,\qquad
 F_d=\int_{s>2d}\chi\dd x .
\]
The contribution to $M_d$ from $s<-d$ is $o_d(t^2)$ by
\eqref{eq:missing}. On $I$, replacement of $\chi$ by the graph
indicator in \eqref{eq:extra} costs at most $4d(Ct^2+o_d(t^2))$.
The resulting moment is $\int_\T b^2\dd\theta$, since the integral
of $2|s|$ between $0$ and $b$ is $b^2$ for either sign of $b$.
It follows from \eqref{eq:height} that
\begin{equation}\label{eq:moment}
 \limsup M_d/t^2\le(\|f\|_2+C\sqrt d)^2+Cd .
\end{equation}

On $s\le0$, $(\eta |x|^2-1)(\chi-\chi_0)=2|s||\chi-\chi_0|$.
For $0<s\le2d$ the left hand expression is at most $2s\chi$,
and on $s>2d$ it equals $-\chi$. Thus \eqref{eq:identity} and
Lemma~\ref{lem:tail} give
\begin{equation}\label{eq:two}
 D\ge E_d-M_d+F_d-o_d(t^2),\qquad t^2\le M_d+F_d ,
\end{equation}
where the second assertion uses the definition of $q$.
In \eqref{eq:two} use first $F_d\ge0$ and then $F_d\ge t^2-M_d$.
Passing to the
liminf by \eqref{eq:lsc} and \eqref{eq:moment} and letting $d\downarrow0$
gives
\begin{align}
 \liminf D/t^2 &\ge\int_B|\nabla W|^2\dd x-\|f\|_2^2,
       \label{eq:bound-one}\\
 \liminf D/t^2 &\ge\int_B|\nabla W|^2\dd x+1-2\|f\|_2^2.
       \label{eq:bound-two}
\end{align}
If $\lambda=0$, then $f=0$ by \eqref{eq:center}, so
\eqref{eq:bound-two} gives a lower bound of one. This contradicts
$D/t^2\le K(a/t)^2\to0$. In particular $\lambda>0$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:compact}]
The trace satisfies
\begin{equation}\label{eq:harmonic}
 \int_B|\nabla W|^2\dd x\ge 2\pi\sum_{n\in\mathbb Z}|n||f_n|^2 .
\end{equation}
Indeed, for the radial Fourier coefficient $c_n(r)$ of $W$, Parseval
gives the energy contribution divided by $2\pi$ as
\[
 \int_0^1\left(r|c_n'|^2+\frac{n^2}{r}|c_n|^2\right)\dd r .
\]
The coefficients are locally absolutely continuous and tend to $f_n$
at $r=1$. For $n\ne0$ the integrand dominates $|n|(|c_n|^2)'$ by
completion of the square. Finiteness of the second term gives lower
endpoints tending to zero along which $c_n$ tends to zero. Integration
and summation prove \eqref{eq:harmonic}. Equality holds for the harmonic
extension, with coefficients $r^{|n|}f_n$, by direct integration.

Thus $f\in H^{1/2}(\T)$, and its zero mean gives
$\int_B|\nabla W|^2\dd x-\|f\|_2^2\ge Q(f)$. Take $h=f/\lambda$.
By \eqref{eq:center} we have $\D(h)=\|h\|_1=1$, and
$\|tf-ah\|_1=|t\lambda-a|=o(a)$. Equations \eqref{eq:graph} and
\eqref{eq:first} prove \eqref{eq:compact}. Finally, \eqref{eq:bound-one}
and $a/t\to\lambda>0$ give
\[
 \liminf\J(\Omega)=\liminf\frac{2\pi D}{a^2}
 \ge \frac{2\pi Q(f)}{\lambda^2}=2\pi Q(h).
 \qedhere
\]
\end{proof}

\section{The sharp circle inequality}\label{sec:circle}

\begin{theorem}\label{thm:circle}
For every real mean-zero $h\in H^{1/2}(\T)$,
\begin{equation}\label{eq:sharp}
 \D(h)^2\le R_* Q(h),\qquad
 R_*=\frac{16}{\pi}\left(\frac{\pi}{2}+\log 2-\frac{\pi^2}{8}\right).
\end{equation}
The constant is optimal. Among functions with $\D(h)>0$, equality
holds precisely for
\begin{equation}\label{eq:class}
 h(\theta)=c\,p_*(\theta-\beta)+y\cdot e_\theta,\qquad
 c>0,\quad\beta\in\R,\quad y\in\R^2.
\end{equation}
For these functions $\|h\|_1=\D(h)$ if and only if $y=0$.
Moreover, $\|p_*\|_1=Q(p_*)=R_*$.
\end{theorem}

\subsection{Duality}

Let
\begin{align*}
 \G&=\{g\in L^\infty(\T;\R): |g|\le1\ \text{a.e.},\ g_1=g_{-1}=0\},\\
 R(g)&=2\pi\sum_{|n|\ge2}\frac{|g_n|^2}{|n|-1}.
\end{align*}
The dual description of the distance and the associated energy bound are
\begin{equation}\label{eq:dual}
 \D(h)=\max_{g\in\G}\int_\T hg\dd\theta,\qquad
 \left|\int_\T hg\dd\theta\right|^2\le Q(h)R(g)\quad(g\in\G).
\end{equation}
Indeed, every $g\in\G$ annihilates the first harmonics and has norm
at most one as a functional on $L^1$. Conversely, if $\D(h)>0$, the
functional $y\cdot e_\theta+c h\mapsto c\D(h)$ on the real span of $h$
and the first harmonics has norm at most one by the definition of
$\D$. Hahn--Banach extension and $L^1$ duality give a maximizer in
$\G$. At zero distance take $g=0$. The inequality follows from
Parseval, $h_0=0$, and weighted Cauchy--Schwarz.

The mean of $g$ is free. Although it does not enter $R(g)$ explicitly,
it determines the range of the remaining Fourier coefficients under
the constraint $|g|\le1$. We first optimize at a fixed mean.

\subsection{A comparison of integral means}

\begin{lemma}\label{lem:dual}
Let $g\in\G$ and $\alpha=\pi(1+g_0)/2$. Then
\begin{equation}\label{eq:series}
 R(g)\le\frac{16}{\pi}S(\alpha),\qquad
 S(\alpha)=\sum_{j=1}^\infty
        \frac{\sin^2(j\alpha)}{j^2(2j-1)} .
\end{equation}
The maximum of $R$ on $\G$ is $R_*$, and its maximizers are precisely
the rotations of $g_*(\theta)=\sgn(\cos 2\theta)$ up to null sets.
\end{lemma}

\begin{proof}
Put $m=g_0$. For $|m|=1$ the function is constant almost everywhere
and $R(g)=0$. Suppose $|m|<1$, so $0<\alpha<\pi$.
Identifying $B$ with the complex unit disk, define
\[
 F(z)=m+2\sum_{n\ge2}g_nz^n,\qquad |z|<1.
\]
Its real part is the Poisson extension of $g$,
\[
 \Re F(z)=\frac{1}{2\pi}\int_\T
        \frac{1-|z|^2}{|e^{i\theta}-z|^2}g(\theta)\dd\theta .
\]
Strict positivity of the kernel gives $-1<\Re F<1$. The first-harmonic
constraint gives $F'(0)=0$.

A conformal map of the disk onto this strip taking $0$ to $m$ is
\begin{equation}\label{eq:strip}
 \begin{aligned}
 H_\alpha(z)
 &=-1+\frac{2}{\pi i}
    \log\left(\frac{e^{i\alpha}-z}{1-e^{i\alpha}z}\right)\\
 &=m+\frac4\pi\sum_{j\ge1}\frac{\sin(j\alpha)}{j}z^j .
 \end{aligned}
\end{equation}
Indeed, the fractional linear transformation is its own inverse and
has imaginary part $\sin\alpha\,(1-|z|^2)/|1-e^{i\alpha}z|^2$.
It maps the disk onto the upper half-plane, where we take the argument
in $(0,\pi)$. Expanding the logarithm about zero gives the stated series.
Thus $\phi=H_\alpha^{-1}\circ F$ maps the disk into itself and satisfies
$\phi(0)=\phi'(0)=0$. The maximum modulus principle applied to
$\phi(z)/z^2$ gives $|\phi(z)|\le |z|^2$, with strict inequality away
from zero unless $\phi(z)=e^{i\gamma}z^2$ for some $\gamma\in\R$.

For $0<r<1$, Littlewood's subordination principle \cite{Littlewood}
compares the means of $|F-m|^2$ at radius $r$ and $|H_\alpha-m|^2$
at radius $r^2$. In coefficients this reads
\begin{equation}\label{eq:means}
 4\sum_{n\ge2}|g_n|^2 r^{2n}
 \le \frac{16}{\pi^2}\sum_{j\ge1}
          \frac{\sin^2(j\alpha)}{j^2}r^{4j}.
\end{equation}
We give the argument to track strictness. Let $U$ be the harmonic
extension to $|w|<r^2$ of the boundary values of $|H_\alpha(w)-m|^2$,
continuous on the closed disk. At every interior point,
\[
 U(w)>|H_\alpha(w)-m|^2,
\]
because the variance of $H_\alpha-m$ on the boundary with respect to
the Poisson probability measure is strictly positive.
Now $U\circ\phi$ is harmonic on $|z|<r$ and continuous up to the
boundary. Its mean on $|z|=r$ is $U(0)$, the mean of $|H_\alpha-m|^2$
on $|w|=r^2$. This gives \eqref{eq:means} by Parseval. The inequality
is strict at every radius unless $\phi(z)=e^{i\gamma}z^2$, in which
case it is an equality at every radius.

Multiplying \eqref{eq:means} by $2\pi r^{-3}$ and integrating over
$0<r<1$ gives \eqref{eq:series}. Indeed, both signs of the frequency
contribute equally to $R(g)$, and
\[
 \int_0^1 r^{2n-3}\dd r=\frac{1}{2(n-1)},\qquad
 \int_0^1 r^{4j-3}\dd r=\frac{1}{2(2j-1)} .
\]
All summands are nonnegative, and the equality condition is preserved.
The bound is attained for every prescribed $m\in(-1,1)$. Indeed, let
$q_\alpha$ be $1$ on $(-\alpha,\alpha)$ modulo $2\pi$ and $-1$
elsewhere. Its mean is $m$ and its Fourier coefficients at $j\ge1$
are $2\sin(j\alpha)/(\pi j)$ by direct integration. Thus
$g(\theta)=q_\alpha(2\theta+\gamma)$ belongs to $\G$ and corresponds
to $F(z)=H_\alpha(e^{i\gamma}z^2)$ in \eqref{eq:strip}. Uniqueness of
Fourier coefficients gives all equality cases at this mean.

To optimize the mean, represent the weights as moments,
\[
 \frac{1}{j^2(2j-1)}=\int_{[0,1]^3}(xyz^2)^{j-1}\dd x\dd y\dd z .
\]
For $0\le u<1$, summation of a geometric series yields
\begin{align*}
 \sum_{j\ge1}u^{j-1}\sin^2(j\alpha)
 &=\frac{1}{2(1-u)}-\frac12\Re\frac{e^{2i\alpha}}{1-ue^{2i\alpha}}\\
 &=\frac{(1+u)\sin^2\alpha}
 {(1-u)((1-u)^2+4u\sin^2\alpha)} .
\end{align*}
For each such $u$ the last expression increases strictly with
$\sin^2\alpha$. Integrate at $u=xyz^2$ and use Tonelli's theorem.
Since $S$ is finite, its unique maximum on $[0,\pi]$ is at
$\alpha=\pi/2$, or $m=0$.

Since $q_{\pi/2}(\theta)=\sgn(\cos\theta)$ almost everywhere, the
maximizers are exactly $g(\theta)=\sgn(\cos(2\theta+\gamma))$.

Finally, only odd $j$ contribute to $S(\pi/2)$. Use
\[
 \frac{1}{j^2(2j-1)}=\frac4{2j-1}-\frac2j-\frac1{j^2}.
\]
The sum of $1/j^2$ over positive odd $j$ is $\pi^2/8$ by Parseval
for $\sgn(\cos\theta)$. The first two terms together contribute
\begin{align*}
 4\sum_{k\ge0}\left(\frac1{4k+1}-\frac1{4k+2}\right)
 &=4\int_0^1\frac{1-x}{1-x^4}\dd x\\
 &=\left[2\log(1+x)-\log(1+x^2)+2\arctan x\right]_0^1\\
 &=\log 2+\frac{\pi}{2}.
\end{align*}
Thus $16S(\pi/2)/\pi=R_*$, as claimed.
\end{proof}

\subsection{Extremizers and their centers}

\begin{proof}[Proof of Theorem~\ref{thm:circle}]
Equation \eqref{eq:dual} and Lemma~\ref{lem:dual} imply
\eqref{eq:sharp}. The series \eqref{eq:profile} converges absolutely
and uniformly, and its coefficients are zero for $|n|\le1$ and equal
to $(g_*)_n/(|n|-1)$ for $|n|\ge2$. Hence $p_*\in H^{1/2}(\T)$ and
\begin{equation}\label{eq:equality}
 Q(p_*)=\int_\T p_*g_*\dd\theta=R_*,\qquad \D(p_*)=R_* .
\end{equation}
For the distance, the pairing gives the lower bound and
\eqref{eq:sharp} gives the upper bound.

If equality holds in \eqref{eq:sharp} with $\D(h)>0$, any maximizer
$g$ in \eqref{eq:dual} must maximize $R$ and give equality in weighted
Cauchy--Schwarz. Positivity of the pairing gives $c>0$ with
$h_n=cg_n/(|n|-1)$ for every $|n|\ge2$. Lemma~\ref{lem:dual} gives
\eqref{eq:class}. Conversely, rotations and addition of a first harmonic
preserve both $Q$ and $\D$, so \eqref{eq:equality} proves sufficiency
by homogeneity.

For every real integrable $\pi$-periodic $p$, antipodal pairing gives
\begin{equation}\label{eq:pairing}
 \int_\T|p(\theta)+y\cdot e_\theta|\dd\theta
 =\int_\T\max\{|p(\theta)|,|y\cdot e_\theta|\}\dd\theta
\end{equation}
by the identity $(|a+b|+|a-b|)/2=\max\{|a|,|b|\}$. In particular
$\D(p)=\|p\|_1$. For $p=c\,p_*(\,\cdot-\beta)$, equality of
\eqref{eq:pairing} with $\|p\|_1$ implies $|y\cdot e_\theta|\le |p(\theta)|$
everywhere by continuity. Since only odd $j$ occur in \eqref{eq:profile},
$p$ vanishes at $\beta+\pi/4$ and $\beta+3\pi/4$. The corresponding
directions are orthogonal, forcing $y=0$.
\end{proof}

\section{Smooth convex perturbations and the sharp limit}\label{sec:recovery}

\begin{proposition}\label{prop:recovery}
Let $h$ be a real mean-zero trigonometric polynomial with $\D(h)>0$.
For all sufficiently small $\tau>0$ the set
$\Omega_\tau=\{0\}\cup G(\tau h)$ belongs to $\mathcal C$, and
\begin{align}
 \pi A(\Omega_\tau)&=\tau\D(h)+O_h(\tau^2), \label{eq:asymmetry}\\
 \frac{\pi}{2}-4T(\Omega_\tau)&=\tau^2Q(h)+O_h(\tau^3).
 \label{eq:torsion}
\end{align}
In particular,
\begin{equation}\label{eq:recover}
 \lim_{\tau\downarrow0}\J(\Omega_\tau)
     =\frac{2\pi Q(h)}{\D(h)^2}.
\end{equation}
\end{proposition}

\begin{proof}
The radial function of $\Omega_\tau$ is
$R_\tau(\theta)=\sqrt{1+2\tau h(\theta)}$, and
$|\Omega_\tau|=\pi+\tau\int_\T h\dd\theta=\pi$.
Let $\xi$ be a smooth radial cutoff supported in $1/2<r<3/2$, equal
to one on $[3/4,5/4]$ and taking values in $[0,1]$. The smooth function
\[
 x\longmapsto s-\tau\xi(r)h(\theta)
\]
equals $s$ near zero and has Hessian bounded below by
$\tfrac12\mathrm{Id}$ for small $\tau$, since the perturbation has
bounded second derivatives before multiplication by $\tau$. Outside
$3/4\le r\le5/4$ this function has the sign of $s$ for small $\tau$.
Its negative sublevel set is therefore exactly $\Omega_\tau$.
Strict convexity follows by restriction to line segments, and the
radial parametrization gives a smooth boundary.

Let $z_\tau$ be a best center. By the triangle inequality,
\[
 |B\diff(z_\tau+B)|\le 2|\Omega_\tau\diff B|=2\tau\|h\|_1 .
\]
For a horizontal translation of length $l$, the horizontal sections
of the two disks at height $|y|\le1/2$ have symmetric difference of
length $2\min\{l,2\sqrt{1-y^2}\}\ge2\min\{l,1\}$. Integration and
rotation give $|z_\tau|=O_h(\tau)$. By \eqref{eq:translate},
\[
 |\Omega_\tau\diff(\tau y+B)|
 =\tau\int_\T|h-y\cdot e_\theta|\dd\theta+O(\tau^2)
\]
uniformly for bounded $y$. Taking $y=z_\tau/\tau$ gives the lower
estimate in \eqref{eq:asymmetry}. For the upper estimate take a minimizer
for $\D(h)$, which exists by continuity and the lower bound
$4|y|-\|h\|_1$ for the integral. In particular $A(\Omega_\tau)>0$
for small positive $\tau$.

For the energy expansion put $v_\tau=2u_{\Omega_\tau}$ and
$P_\tau=v_\tau+s$ inside $\Omega_\tau$. Since $\Delta s=2$, $P_\tau$
is weakly harmonic there. Apply \eqref{eq:identity} about the original
center zero with $d=d_0$. The domain lies in $s<d_0$ for small $\tau$,
and the moment on each ray is the oriented integral of $2s$ from
$0$ to $\tau h(\theta)$. Hence
\begin{equation}\label{eq:exact}
 \frac{\pi}{2}-4T(\Omega_\tau)
 =\int_{\Omega_\tau}|\nabla P_\tau|^2\dd x-\tau^2\|h\|_2^2 .
\end{equation}

The harmonic extension $H(r e_\theta)=\sum_n h_n r^{|n|}e^{in\theta}$
is a real harmonic polynomial on the whole plane. Define a boundary
correction by
\[
 J_\tau(r e_\theta)=\tau\xi(r)
       \big[h(\theta)-H(R_\tau(\theta)e_\theta)\big].
\]
Since $R_\tau-1=O_h(\tau)$ in $C^1$ and $H(e_\theta)=h(\theta)$,
the chain rule gives $\|J_\tau\|_{C^1}=O_h(\tau^2)$. On the boundary
$\tau H+J_\tau=\tau h=s$. Thus
$P_\tau-\tau H-J_\tau\in H^1_0(\Omega_\tau)$ by the trace theorem on
this smooth domain. Testing harmonicity of $P_\tau-\tau H$ with that
function yields
\[
 \|\nabla(P_\tau-\tau H)\|_{L^2(\Omega_\tau)}
 \le \|\nabla J_\tau\|_{L^2(\Omega_\tau)}=O_h(\tau^2).
\]
Since $\nabla H$ is bounded on the disk of radius two and
$|\Omega_\tau\diff B|=O_h(\tau)$, we conclude that
\[
 \int_{\Omega_\tau}|\nabla P_\tau|^2\dd x
 =\tau^2\int_B|\nabla H|^2\dd x+O_h(\tau^3).
\]
Now \eqref{eq:exact}, equality in \eqref{eq:harmonic}, and $h_0=0$
prove \eqref{eq:torsion}. Combining the two expansions proves
\eqref{eq:recover}.
\end{proof}

\subsection{Proofs of the main results}

\begin{proof}[Proof of Theorem~\ref{thm:constant}]
If the lower bound failed in $\mathcal U$, there would be a sequence
with $0<A(\Omega_k)\to0$ and $\J(\Omega_k)\le C_*-\delta$ for some
$\delta>0$. Translate to best disks and apply
Proposition~\ref{prop:compact}. On the extracted subsequence,
\eqref{eq:compact-lower}, Theorem~\ref{thm:circle}, and $\D(h)=1$ give
\begin{equation}\label{eq:chain}
 \liminf_{k\to\infty}\J(\Omega_k)\ge 2\pi Q(h)
 \ge \frac{2\pi}{R_*}
 =\frac{\pi^2}{4\pi+8\log 2-\pi^2}=C_* ,
\end{equation}
a contradiction.

For the reverse inequality let $h^{(N)}$ be the sum of the first $N$
terms in \eqref{eq:profile}. Each polynomial is $\pi$-periodic and has
a nonzero second harmonic. Thus \eqref{eq:pairing} gives
$\D(h^{(N)})=\|h^{(N)}\|_1>0$. Uniform convergence and convergence
of the energy series give
\[
 \D(h^{(N)})\longrightarrow R_*,\qquad Q(h^{(N)})\longrightarrow R_* .
\]
For each $N$ choose $\tau_N>0$ so small that the domain of
Proposition~\ref{prop:recovery} for $h=h^{(N)}$ is in $\mathcal C$,
has asymmetry in $(0,1/N)$, and has quotient within $1/N$ of
\eqref{eq:recover}. Its quotient tends to $2\pi/R_*$. This proves the
upper bound in $\mathcal C$. Both limits in \eqref{eq:main} follow
by monotonicity of the infima as $\eps$ decreases.
Finally, $S(\pi/2)>1$ in \eqref{eq:series}
since the first summand is one and the third is positive. Consequently
$2\pi/R_*=\pi^2/(8S(\pi/2))<\pi^2/8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Starting from an arbitrary subsequence, apply Proposition~\ref{prop:compact}
to obtain a further subsequence with profile $h$. Both inequalities
in \eqref{eq:chain} are equalities. By Theorem~\ref{thm:circle} and
$\|h\|_1=\D(h)=1$, there is $\beta\in\R$ such that
\[
 h=\frac{p_*(\,\cdot-\beta)}{\|p_*\|_1}.
\]
Equation \eqref{eq:compact} gives \eqref{eq:rigidity} along this further
subsequence. If \eqref{eq:rigidity} failed along the full sequence,
the left hand side divided by $a_k$ would stay bounded away from zero
on some subsequence, contradicting the preceding conclusion.
\end{proof}

\subsection{Comparison with ellipses}

The first Fourier truncation gives the quotient $\pi^2/8$ since
$Q(\cos 2\theta)=\pi$ and $\|\cos 2\theta\|_1=4$. To see directly that
this is the ellipse limit, let
\[
 E_\tau=\{x:m_\tau(x)<1\},\qquad
 m_\tau(x)=e^{-2\tau}x_1^2+e^{2\tau}x_2^2 .
\]
By differentiation and the boundary condition,
\[
 u_{E_\tau}=\frac{1-m_\tau}{2(e^{-2\tau}+e^{2\tau})}.
\]
The area-preserving change of variables to $B$ gives
$8T(E_\tau)/\pi=1/\cosh(2\tau)$. The radial height satisfies
\[
 \frac12\left(\frac{1}{m_\tau(e_\theta)}-1\right)
 =\tau\cos(2\theta)+O(\tau^2)
\]
uniformly in $\theta$. By \eqref{eq:graph}, replacing $E_\tau$ by
$G(\tau\cos(2\,\cdot))$ changes the infimum of the disk differences
by at most $O(\tau^2)$. Thus \eqref{eq:asymmetry} and \eqref{eq:pairing}
give $\pi A(E_\tau)=4\tau+O(\tau^2)$ as $\tau\downarrow0$.
The relative deficit is $2\tau^2+O(\tau^4)$, so
$\J(E_\tau)\to\pi^2/8$.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}